\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=1.10in,headheight=15pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,booktabs,microtype}
\usepackage{xcolor}
\definecolor{ink}{RGB}{18,70,92}
\usepackage[hidelinks]{hyperref}
\hypersetup{colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink,
pdftitle={Recovering Gaussian prime-pair counts from the zeros of divisor exponential sums},pdfauthor={Rui Hao}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\numberwithin{equation}{section}
\newcommand{\ii}{\mathrm i}
\newcommand{\e}{\mathrm e}
\newcommand{\Nm}{\mathrm N}
\newcommand{\G}{\mathbb Z[\ii]}
\newcommand{\ord}{\Omega}
\newcommand{\ZZ}{\mathcal Z}
\newcommand{\PP}{\mathcal P}
\newcommand{\AAx}{\mathcal A}
\newcommand{\EE}{\mathcal E}
\newcommand{\eps}{\varepsilon}
\newcommand{\ts}{t_*}
\allowdisplaybreaks[1]
\date{}
\title[Recovering Gaussian prime-pair counts]{Recovering Gaussian prime-pair counts\\ from the zeros of divisor exponential sums}
\author{Rui Hao}
\dedicatory{\upshape This is the thirty-eighth paper in the series \emph{Complex Geometry of Integers}.}
\subjclass[2020]{Primary 11N32, 30C15. Secondary 11R11, 11R44}
\keywords{Gaussian primes, exponential sums, simple zeros, prime pairs, shrinking discs}
\begin{document}
\begin{abstract}
Fix a nonzero even Gaussian integer \(h\). Let \(p<q\) be rational primes coprime to \(h\) and congruent to \(3\) modulo \(4\), let
\(n\ge4\), and put \(A=pq^{n-2}\). We recover the number of Gaussian
prime pairs \(\beta,A\beta+h\) in a norm annulus by counting elements
whose translates by \(h\) are prime and whose divisor exponential sums have a simple zero in a shrinking disc.
The frequencies are half the logarithms of ratios of prime divisor norms.
For \(2\le\Omega(\alpha)\le n\) we compare the zero condition with
the factorization \(\alpha=A\beta\), where \(\beta\) is prime.
For a disc of radius \(X^{-\delta}\) centred at \((\pi+\ii\log(n-2))/\log(q/p)\), with \(\delta>0\) smaller than half the imaginary part of the centre, the
symmetric difference has size \(O(X^{1-\sigma}(\log X)^{n-1})\),
where \(\sigma=\min\{(n-2)\delta/(2n),1/n\}\) and the norms lie in
\([X,20X]\).
At the critical radius the zero displacement imposes an explicit lower
cutoff on the norm of \(\beta\). The comparison holds independently of
any lower bound for the number of prime pairs.
\end{abstract}
\maketitle

\section{An example with 147}
The factorization \(147=3\cdot7^2\) gives a simple zero of a sum over prime factors.
Both 3 and 7 remain prime in \(\G\), so their Gaussian norms are 9 and 49.
Counting 7 twice, we obtain
\[
 F_{147}(t)=3^{\ii t}+2\cdot7^{\ii t},\qquad
 \ts=\frac{\pi+\ii\log 2}{\log(7/3)}
      \simeq 3.707778+0.818068\ii .
\]
Indeed, \((7/3)^{\ii\ts}=-1/2\).
Now take \(\beta=10000+29\ii\), put \(\alpha=147\beta\) and consider
\[
 F_\alpha(t)=F_{147}(t)+(\Nm\beta)^{\ii t/2},\qquad
 H_\alpha(t)=F_\alpha(t)F_\alpha(-t)-4 .
\]
The two norms
\[
 \Nm\beta=100\,000\,841,\qquad
 \Nm(\alpha+2)=\Nm(1\,470\,002+4263\ii)=2\,160\,924\,053\,173
\]
are rational primes. Thus \(\beta\) and \(147\beta+2\) are Gaussian primes.
For \(X=\Nm\alpha=2\,160\,918\,173\,169\), the disc
\(|t-\ts|<X^{-1/8}\) has radius about \(0.02872\).
It contains exactly one zero of \(H_\alpha\), a simple zero within
\(10^{-11}\) of
\[
             3.712233172374+0.819255811907\ii .
\]
Section~\ref{sec:check} gives the certified bounds.

The converse is the main point. Among Gaussian integers with two to
four prime factors, a zero in this shrinking disc singles out the
pattern \(3\cdot7^2\beta\) up to an exceptional set. We bound that set
before testing the primality of the translate. The same argument
applies to \(pq^{n-2}\) for every fixed \(n\ge4\).

\section{The inverse counting theorem}\label{sec:theorem}
For \(\alpha\in\G\setminus\{0\}\) put \(\Nm\alpha=|\alpha|^2\).
Write \(k=\ord(\alpha)\) for the number of prime factors of \(\alpha\),
counted with multiplicity and up to associates. Order their norms as
\(P_1\le\cdots\le P_k\) and put \(\lambda_j=\tfrac12\log P_j\).
Our functions are
\begin{equation}\label{eq:def}
 F_\alpha(t)=\sum_{j=1}^k\e^{\ii\lambda_jt},\qquad
 H_\alpha(t)=F_\alpha(t)F_\alpha(-t)-k
   =\sum_{j\ne l}\e^{\ii(\lambda_j-\lambda_l)t}.
\end{equation}
The last sum runs over ordered pairs of distinct indices. Equal
prime factors at different indices contribute constant terms.
We count elements of \(\G\) once each, testing the four
unit multiples separately. A zero condition counts an element once
regardless of the number of qualifying zeros.

Fix \(n\ge4\), distinct rational primes \(p<q\) with
\(p\equiv q\equiv3\pmod 4\), and a nonzero \(h\in\G\) with
\(1+\ii\mid h\) and \((h,pq)=1\). Set
\begin{equation}\label{eq:centre}
 A=pq^{n-2},\quad L=\log(q/p),\quad
 \ts=x+\ii y=\frac{\pi+\ii\log(n-2)}{L},\qquad
 C=\frac{(n-1)p^y}{L}.
\end{equation}
For \(X\ge 2\) write \(\AAx_X=\{\alpha\in\G:X\le\Nm\alpha\le20X\}\).
Let \(u,\delta>0\) be fixed and define
\begin{align*}
 \ZZ_X&=\{\alpha\in\AAx_X:2\le\ord(\alpha)\le n,\ 
     H_\alpha\text{ has a simple zero in }|t-\ts|<uX^{-\delta}\},\\
 \PP_X&=\{A\beta\in\AAx_X:\beta\text{ is a Gaussian prime}\}.
\end{align*}
The subset of \(\PP_X\) selected by the radius is
\begin{equation}\label{eq:cut}
 \PP_X^*=
 \begin{cases}
 \PP_X,&0<\delta<y/2,\\
 \{A\beta\in\PP_X:\Nm\beta>X(C/u)^{2/y}\},&\delta=y/2,\\
 \varnothing,&\delta>y/2.
 \end{cases}
\end{equation}

\begin{theorem}\label{thm:main}
With
\[
 \sigma=\min\left\{\frac{(n-2)\delta}{2n},\,\frac1n\right\},
 \qquad \EE_X=X^{1-\sigma}(\log X)^{n-1},
\]
the symmetric difference satisfies
\begin{equation}\label{eq:symmetric}
          \#(\ZZ_X\mathbin{\triangle}\PP_X^*)\ll_{n,p,q,u,\delta}\EE_X .
\end{equation}
The same estimate holds if any zero in the disc is allowed.
\end{theorem}

\begin{corollary}\label{cor:pairs}
The count of \(\alpha\in\ZZ_X\) for which \(\alpha+h\) is a Gaussian
prime equals
\begin{equation}\label{eq:pair}
 \#\{\beta\in\G:A\beta\in\PP_X^*,\ A\beta+h\text{ is a Gaussian prime}\}
       +O_{n,p,q,u,\delta}(\EE_X).
\end{equation}
For \(\delta<y/2\) this recovers the full pair count on the annulus.
\end{corollary}
\begin{proof}
Intersect the two sets in \eqref{eq:symmetric} with the same primality
condition and use the injectivity of \(\beta\mapsto A\beta\).
\end{proof}

The bound in Theorem~\ref{thm:main} is independent of the translate.
The assumptions on \(h\) specify the arithmetic application.
One may intersect with any subset of the annulus, even one depending on
\(X\). For the opening example the error is \(O(X^{31/32}(\log X)^3)\).
In general \(\EE_X=o(X/(\log X)^2)\), so a lower bound of order
\(X/(\log X)^2\) on either side of \eqref{eq:pair} transfers to the other.
The comparison alone supplies no such lower bound.

\subsection{Relation to earlier work}
In Paper VI of this series \cite{Hao6}, a translated pole count
contains a twin-prime term. Paper XXXII \cite{Hao32} studies the zeros
of sums over proper ideal divisors along a vertical line in the Gaussian
lattice. Here the summands in \eqref{eq:def} come from pairs of prime
divisors, and the norm annulus ranges over the full lattice. The
inversion uses the multiplicity \(n-2\) and the inertness of \(p,q\).
In particular, a squarefree condition on \(\Nm\alpha\) would exclude
the entire family \(\PP_X\).

Questions on pairs and almost primes in \(\G\) also arise in the work of
Iwaniec and Jim\'enez Urroz \cite{IJ} on orders of CM elliptic curves
and in the Gaussian analogue of Chen's problem studied by Banerjee and
Rahaman \cite{BR}. Our estimate concerns the error in identifying
the prescribed factor pattern. We count exceptional elements
without sieving for the primality of the translate.

\section{Reduction to one value of the exponential sum}\label{sec:small}
Write \(D=\lambda_k-\lambda_1\). If \(k=2\), then \(H_\alpha(t)=2\cos(Dt)\),
which has no nonreal zeros, including when \(D=0\). We take \(3\le k\le n\)
from now on. All constants in the proof may depend on \(n,p,q,u,\delta\).
For sufficiently large \(X\) the disc lies in \(\Im t\ge y/2\).

\begin{lemma}\label{lem:test}
If \(H_\alpha\) has a zero in the disc, then
\[
                |\e^{\ii D\ts}H_\alpha(\ts)|\ll X^{-\delta}.
\]
\end{lemma}
\begin{proof}
Every frequency \(v=D+\lambda_j-\lambda_l\) of the normalized sum
\(\e^{\ii Dt}H_\alpha(t)\) is nonnegative. On the indicated half-plane
the derivative of each exponential has modulus at most
\(v\e^{-vy/2}\le2/(\e y)\). Integrate the derivative along the segment
from the zero to \(\ts\).
\end{proof}

Set
\[
              \eta=\delta/n,\qquad \theta=\delta/2-\eta=(n-2)\eta/2.
\]
We divide the count according to the size of \(D\). The identity
for \(\theta\) balances the two bounds below.

\begin{lemma}\label{lem:quadratic}
Let \(Q\) have degree at most two and suppose that some coefficient
has modulus at least one. The part of the closed unit disc on which
\(|Q|\le\eps\) lies in at most two discs of radius \(4\sqrt\eps\),
for \(\eps>0\).
\end{lemma}
\begin{proof}
Three such points at pairwise distances at least \(4\sqrt\eps\)
would give, by Lagrange interpolation, a bound \(3\cdot2/16<1\)
on every coefficient. Indeed, the coefficients of each numerator
\((z-z_i)(z-z_j)\) have modulus at most two and the denominators
have modulus at least \(16\eps\). A maximal separated subset therefore
has at most two points and supplies the covering.
\end{proof}

\begin{proposition}\label{prop:small}
There are \(O(\EE_X)\) elements in the annulus with \(3\le k\le n\)
having a zero in the disc and \(D\le(\eta/y)\log X\).
\end{proposition}
\begin{proof}
Fix the first \(k-1\) prime norms, put \(U=P_1\cdots P_{k-1}\), and write
\[
 S=\sum_{j<k}\e^{\ii(\lambda_j-\lambda_1)\ts},\qquad
 T=\sum_{j<k}\e^{-\ii(\lambda_j-\lambda_1)\ts},\qquad
 z=\e^{\ii D\ts}.
\]
Multiplying out gives
\[
 zH_\alpha(\ts)= S+\big(ST-(k-1)\big)z+Tz^2 .
\]
The three coefficients cannot all have modulus less than one, since
\(|S|,|T|<1\) implies \(|ST-(k-1)|>k-2\).
Lemmas~\ref{lem:test} and~\ref{lem:quadratic} confine \(z\) to two
discs of radius \(O(X^{-\delta/2})\). Since \(|z|\ge X^{-\eta}\),
the identity
\[
                 \log P_k=\log P_1-\frac{2}{y}\log|z|
\]
confines \(\log P_k\) to two intervals of length \(O(X^{-\theta})\).
Indeed, the moduli of any two allowed points in one disc differ by
\(O(X^{-\delta/2})\), and the logarithm has derivative at most
\(X^\eta\) between them.

In \([X/U,20X/U]\) the number of integer choices for \(P_k\) is
\(O(1+(X/U)X^{-\theta})\). Whenever a choice is possible,
\(20X/U\ge P_k\ge X^{1/k}\ge X^{1/n}\). The count is thus
\(O(X^{1-\sigma}/U)\), including the cost of rounding.
A Gaussian prime norm specifies at most two prime ideals in \(\G\).
Unique factorization then gives at most \(4\cdot2^k\) elements per
norm tuple, even with repetitions \cite{IR}. Finally,
\[
 \sum_{P_1,\ldots,P_{k-1}}\frac1U
 \le \left(\sum_{m\le20X}\frac1m\right)^{k-1}
 \ll(\log X)^{k-1}.
\]
Summing over \(k\) proves the proposition.
\end{proof}

\section{The factor pattern at large span}\label{sec:large}

The choice of \(\ts\) makes a real projection of the exponential
spiral attain its smallest value at the prescribed norm ratio.
Set \(s=y/x=\log(n-2)/\pi\), and for \(v\ge0\) let
\[
 E(v)=\e^{(-s+\ii)v},\qquad
 f(v)=\Re E(v)+s\Im E(v).
\]
Then \(f'(v)=-(1+s^2)\e^{-sv}\sin v\). The successive local minima
occur at the odd positive multiples of \(\pi\), and their absolute
values decrease strictly. Thus
\begin{equation}\label{eq:projection}
 f(\pi)=-\frac1{n-2},\qquad
 f(v)-f(\pi)\gg_n\min\{(v-\pi)^2,1\}.
\end{equation}
The bound follows near \(\pi\) from \(f''(\pi)>0\), and elsewhere
from uniqueness of the minimum, continuity and \(f(v)\to0\).

\begin{lemma}\label{lem:cluster}
Suppose \(D>(\eta/y)\log X\) and \(H_\alpha\) has a zero in the disc.
For all sufficiently large \(X\) one has \(k=n\). For one of the
two choices
\[
 d_j=\lambda_j-\lambda_1\quad\text{or}\quad d_j=\lambda_k-\lambda_j
\]
the estimates \(d_j=L+O(X^{-\eta/2})\) hold simultaneously for
\(2\le j\le k-1\).
\end{lemma}
\begin{proof}
The two endpoint sums
\[
 B_-=\sum_j E\big(x(\lambda_j-\lambda_1)\big),\qquad
 B_+=\sum_j E\big(x(\lambda_k-\lambda_j)\big)
\]
have product
\[
 B_-B_+=\e^{\ii D\ts}\big(k+H_\alpha(\ts)\big)=O(X^{-\eta})
\]
by Lemma~\ref{lem:test}. At least one sum has modulus bounded
away from zero. Indeed, the index \(j=2\) lies at distance at least
\(D/2\) from one endpoint. For that endpoint, the terms from index
2 and the opposite endpoint both have modulus at most
\(X^{-\eta/2}\). The endpoint itself contributes 1. Applying
\(w\mapsto\Re w+s\Im w\) gives a lower bound
\[
           1-\frac{k-3}{n-2}-O(X^{-\eta/2})\gg_n 1
\]
for the projection. This argument uses distinct indices even
when some frequencies coincide.

The other sum is \(O(X^{-\eta})\). Choose the distances \(d_j\)
from its endpoint. The term at the opposite endpoint has modulus
\(\e^{-yD}\le X^{-\eta}\). Removing that term and projecting gives
\[
  \frac{n-k}{n-2}
      +\sum_{j=2}^{k-1}\big(f(xd_j)-f(\pi)\big)=O(X^{-\eta}).
\]
All terms are nonnegative. Hence \(k=n\), and \eqref{eq:projection}
gives \(xd_j=\pi+O(X^{-\eta/2})\). Now \(\pi/x=L\).
\end{proof}

\begin{proposition}\label{prop:large}
Among the elements of \(\AAx_X\) satisfying the hypotheses of Lemma~\ref{lem:cluster}
with \(3\le k\le n\), at most \(O(X^{1-\theta}\log X)\) lie outside
\(\PP_X\).
\end{proposition}
\begin{proof}
Write \(M\) for the norm at the chosen endpoint and \(R\) for
the norm at the opposite endpoint. Exponentiating twice the
distance estimates shows that
\begin{equation}\label{eq:ratios}
 \frac{P_j}{M}=\frac{a}{b}+O(X^{-\eta/2}),\qquad 2\le j\le n-1,
\end{equation}
where \(a/b=q^2/p^2\) at the lower endpoint and
\(a/b=p^2/q^2\) at the upper endpoint.

First suppose that at least one ratio is inexact. Then
\(1\le |bP_j-aM|\ll MX^{-\eta/2}\) for such an index.
Consequently, for this fixed \(M\) each of the \(n-2\) middle
norms, including any with exact ratio, has at most
\(O(MX^{-\eta/2})\) integer choices. All are comparable to \(M\).
Since \(RM\prod_{j=2}^{n-1}P_j\le20X\), the positive integer \(R\)
has \(O(X/M^{n-1})\) choices. Let \(E_{\rm inexact}\) count the elements in this case. Counting
all middle indices together gives
\[
 E_{\rm inexact}\ll \sum_{M\le20X}
   \big(MX^{-\eta/2}\big)^{n-2}\frac{X}{M^{n-1}}
 \ll X^{1-(n-2)\eta/2}\log X=X^{1-\theta}\log X
\]
after allowing for the bounded multiplicity of norm tuples. The sum may be extended to all positive integers
\(M\le20X\) after applying the bound for admissible \(M\).

If every ratio is exact, then \(b\mid M\) because \((a,b)=1\).
The norm of a Gaussian prime is either a rational prime or the
square of an inert rational prime \cite{IR}. Thus \(M=b\) and
\(P_j=a\) for every middle index. At the upper endpoint this
would give \(P_n=q^2\), impossible for large \(X\) since
\(P_n\ge X^{1/n}\). At the lower endpoint the first \(n-1\)
prime factors have norms \(p^2,q^2,\ldots,q^2\). Their product
is associated to \(A\). Absorbing the unit into the remaining
prime gives \(\alpha=A\beta\).
\end{proof}

\section{Displacement of the simple zero}\label{sec:transfer}

It remains to decide which elements of \(\PP_X\) contribute.
The zero of
\[
 F_A(t)=p^{\ii t}\big(1+(n-2)\e^{\ii Lt}\big)
\]
at \(\ts\) is simple, with \(F_A'(\ts)=-\ii Lp^{\ii\ts}\).
For \(A\beta\in\PP_X\), write \(B=\Nm\beta\),
\(\Lambda=\tfrac12\log B\) and \(z(t)=\e^{\ii\Lambda t}\).
Direct expansion gives
\begin{equation}\label{eq:transfer}
 z(t)H_{A\beta}(t)=F_A(t)+z(t)\big(F_A(t)F_A(-t)-(n-1)\big)
                       +z(t)^2 F_A(-t).
\end{equation}

\begin{lemma}\label{lem:displacement}
In a fixed sufficiently small disc about \(\ts\) there is exactly
one zero \(t_\beta\) of \(H_{A\beta}\) for all large \(X\).
It is simple and satisfies, uniformly for \(A\beta\in\PP_X\),
\begin{align}
 t_\beta-\ts&=\frac{(n-1)\e^{\ii\Lambda\ts}}{F_A'(\ts)}
                  +O(X^{-y}\log X),\label{eq:complex}\\
 |t_\beta-\ts|&= C B^{-y/2}+O(X^{-y}\log X).\label{eq:radius}
\end{align}
\end{lemma}
\begin{proof}
Choose a closed disc in the upper half-plane containing no zero
of \(F_A\) except its centre \(\ts\). Since \(B\asymp X\),
the right side of \eqref{eq:transfer} converges uniformly there to
\(F_A\). Rouch\'e's theorem gives one zero counted with multiplicity,
as \(z\) never vanishes.

Put \(\xi=z(\ts)\) and set \(t=\ts+\xi w\). For bounded \(w\),
\(z(t)/\xi=1+O(|\xi|\log X)\). Dividing \eqref{eq:transfer} by
\(\xi\) and expanding gives
\[
 \frac{z(t)H_{A\beta}(t)}{\xi}
    =F_A'(\ts)w-(n-1)+O(|\xi|\log X).
\]
On the circle of radius one about \((n-1)/F_A'(\ts)\) the error
is smaller than the modulus of the linear polynomial for large
\(X\). A second application of Rouch\'e's theorem places the zero
inside this circle in the \(w\)-plane. Substitution yields
\eqref{eq:complex}, since \(|\xi|=B^{-y/2}\).
Taking absolute values gives \eqref{eq:radius}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Propositions~\ref{prop:small} and~\ref{prop:large} bound the number
of elements outside \(\PP_X\) with any zero in the disc by
\(O(\EE_X)\). Inside \(\PP_X\), every element has exactly \(n\)
prime factors and the relevant zero is simple. Its distance from
\(\ts\) is uniformly comparable to \(X^{-y/2}\) by
\eqref{eq:radius}. Thus all elements of \(\PP_X\) qualify for
\(\delta<y/2\) and none qualify for \(\delta>y/2\), once \(X\)
is sufficiently large.

For \(\delta=y/2\), multiply \eqref{eq:radius} by \(X^{y/2}\).
Writing \(v=B/X\), the new main term is \(Cv^{-y/2}\).
The variable \(v\) belongs to the fixed compact interval
\([1/\Nm A,20/\Nm A]\), and the derivative of this strictly
decreasing function is bounded away from zero there. Comparison
with \(u\) therefore gives the strict cutoff in \eqref{eq:cut},
apart from a possible layer
\[
      |B-X(C/u)^{2/y}|\ll X^{1-y/2}\log X .
\]
The mean value estimate also holds at the endpoints, extending
the compact interval to include the fixed cutoff if necessary.
Each integer \(B\) gives at most eight Gaussian primes, so the
layer costs \(O(1+X^{1-y/2}\log X)\) elements. This is
\(O(\EE_X)\) because \(\sigma\le (n-2)y/(4n)<y/2\).
This proves both assertions.
\end{proof}

At the critical scale one can recover counts on subannuli.
For \(0<a<b\), subtract the counts for the two radii
\(Ca^{-y/2}X^{-y/2}\) and \(Cb^{-y/2}X^{-y/2}\), taking the
larger radius first. The difference in \eqref{eq:pair} imposes
\(aX<\Nm\beta\le bX\) in addition to the original annulus
condition, with the same order of error.

\section{Verification of the opening example}\label{sec:check}
The program \texttt{anc/gaussian.py} verifies the two rational
primality assertions by trial division through the integer square
root. It uses Arb ball arithmetic \cite{Arb} at 192 bits for the two
contour comparisons below. The output is in \texttt{anc/gaussian.txt}.

For \(r=X^{-1/8}\) and \(|w|=r\), the identity
\(F_{147}(\ts+w)=3^{\ii(\ts+w)}(1-\e^{\ii Lw})\) gives
\[
 3^{-y-r}(1+2Lr-\e^{Lr})\le |F_{147}(\ts+w)|
                 \le 3^{-y+r}(\e^{Lr}-1).
\]
The lower estimate follows by retaining the linear term and bounding
the Taylor remainder by \(\e^{Lr}-1-Lr\).
Let \(U\) denote the upper bound, \(V=3^{y+r}+2\cdot7^{y+r}\) and
\(Z=B^{-(y-r)/2}\). For \(t=\ts+w\), the program verifies
\[
 \big|z(t)H_\alpha(t)-F_{147}(t)\big|
    \le Z(3+UV)+Z^2V <0.00219<0.00948<|F_{147}(t)|.
\]
The zeros of \(F_{147}\) are spaced \(2\pi/L>r\) apart.
Rouch\'e's theorem therefore gives exactly one zero counted with
multiplicity in the disc.

For the smaller disc let \(c\) be the decimal centre in Section~1
and put \(\eps=10^{-11}\). This disc lies inside the preceding one.
With \(d_{jl}=\lambda_j-\lambda_l\), set
\[
 M_2=\sum_{j\ne l}d_{jl}^2
       \exp\big(-d_{jl}\Im c+|d_{jl}|\eps\big).
\]
This bounds \(|H_\alpha''|\) on the smaller disc. The computed
inequalities
\[
 |H_\alpha(c)|+\tfrac12 M_2\eps^2 <2.20\cdot10^{-10}
       <6.57\cdot10^{-9}<|H_\alpha'(c)|\eps
\]
allow comparison with \(H_\alpha'(c)(t-c)\) on the boundary.
This proves the stated enclosure. The asymptotic bounds in
Theorem~\ref{thm:main} are independent of this computation.

\section*{Research direction, AI assistance and human review}
Rui Hao directed the research on recovering arithmetic information from complex zeros in the series Complex Geometry of Integers. He selected the inversion result for separate treatment and the example with 147 for the opening discussion.

OpenAI's ChatGPT and Codex assisted with the mathematical development, proof review, literature checks, verification code and preparation of the English manuscript. AI tools generated most of the text. The computational checks certify the opening example. The general counting estimates are proved analytically.

Rui Hao has reviewed and understood parts of this work without independently checking every proof. He has authorized public posting of this version.

\smallskip
\noindent\textit{Rights notice.} HEX NOAI 1.0. No permission is granted to use this manuscript for training or fine-tuning AI models without the rights holder's express written consent.

\end{document}